\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}

\usetikzlibrary{arrows.meta,patterns,positioning}
\PassOptionsToPackage{colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black}{hyperref}
\usepackage{orcidlink}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\preceqcoeff}{\preceq}
\DeclareMathOperator{\parity}{par}
\newcommand{\OEIS}[1]{\href{https://oeis.org/#1}{\texttt{#1}}}

\title[Growth Constant of Domino-Tileable Polyominoes]{An Explicit Upper Bound on the Growth Constant of Domino-Tileable Polyominoes}

\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}
\date{\today}


\begin{document}

\begin{abstract}
Let $a(n)$ count free edge-connected polyominoes of area $2n$ that admit a domino tiling, with holes allowed and each shape counted once (OEIS~\OEIS{A056785}). We prove that $\mu=\lim_{n\to\infty}a(n)^{1/n}$ exists and satisfies
\[
  \mu\le b=15.408541,\qquad \sqrt{\mu}<3.92538,\qquad
  \sum_{n\ge1}a(n)b^{-n}<0.8197.
\]
Enumeration through area $10$ sharpens the series bound to $0.5318$. The lower bound $\lambda>4.00253$ of Barequet, Rote, and Shalah for Klarner's constant gives $\mu/\lambda^2<0.96182$ for the exponential rate of the fraction of tileable shapes at area $2n$.

A weight function selects a unique tiling of each tileable region. The absolute weight change on flipping an alternating cycle equals its area. We use this identity to exclude certain parallel pairs and four-domino pinwheels. Each banned parallel partner records an earlier placement, allowing us to detect pinwheels before splitting the frontier. We correct the recurrences through degree six and verify an integer certificate on $4{,}959{,}006$ rows.
\end{abstract}

\maketitle

\section{Introduction and main results}
\label{sec:intro}

A \emph{polyomino} (or \emph{site lattice animal}) of area $N$ is an edge-connected finite subset of $N$ unit cells in the square lattice $\ZZ^2$. Holes are permitted. Let $A(N)$ denote the number of \emph{free} polyominoes of area $N$ (considered up to lattice isometries, \OEIS{A000105}). By Klarner's classical supermultiplicativity argument~\cite{Klarner1967}, the growth constant
\[
\lambda \;=\; \lim_{N\to\infty} A(N)^{1/N},
\]
known as \emph{Klarner's constant}, exists and is finite. We use the bounds
\[
4.00253 \;<\; \lambda \;\le\; 4.5238,
\]
where the lower bound is due to Barequet, Rote, and Shalah~\cite{BarequetRoteShalah2016} (resolving the long-standing problem of proving $\lambda > 4$) and the upper bound is due to Bui~\cite{Bui2025} (improving on Barequet and Shalah's $\lambda \le 4.5252$~\cite{BarequetShalah2022}).

In this paper we study the subfamily of \emph{domino-tileable polyominoes} (also called \emph{polydominoes}). Let $a(n)$ denote the number of free polyominoes of area $2n$ that admit \emph{at least one} tiling by $1\times 2$ and $2\times 1$ dominoes (\OEIS{A056785}). Holes are allowed, and each tileable shape is counted \emph{once} regardless of how many distinct domino tilings it admits. The first ten values of $a(n)$ are
\[
1,\; 4,\; 23,\; 211,\; 2227,\; 25824,\; 310242,\; 3818983,\; 47752136,\; 604425323,
\]
with $a(10)/a(9) \approx 12.66$. Since every domino-tileable polyomino of area $2n$ is in particular a free polyomino of area $2n$, we have the trivial comparison $a(n) \le A(2n)$, and hence $\mu \le \lambda^2$, where $\mu = \lim_{n\to\infty} a(n)^{1/n}$. Inserting the upper bound $\lambda \le 4.5238$~\cite{Bui2025} gives only $\mu \le \lambda^2 \le 20.4648$.

\begin{theorem}\label{thm:main}
Let $t(n)$ and $a(n)$ count domino-tileable polyominoes of area $2n$ up to translations and up to all lattice isometries, respectively. Holes are allowed. The limit $\mu=\lim_{n\to\infty}a(n)^{1/n}$ exists. For $b=15.408541$,
\[
  \sum_{n\ge1}2n\,t(n)b^{-n}\le \frac{31850000000}{4294967296}-1,
  \qquad
  \sum_{n\ge1} a(n)b^{-n}<0.8197.
\]
In particular $\mu\le b$ and $\sqrt{\mu}<3.92538<4$.
\end{theorem}

Remark~\ref{rem:small} sharpens the second sum to $0.5318$ using an additional enumeration through area $10$.

\begin{corollary}[Explicit exponential rarity of domino-tileable polyominoes]\label{cor:rarity}
Let $A(2n)$ be the number of all free polyominoes of area $2n$ (\OEIS{A000105}). Combining Theorem~\ref{thm:main} with the lower bound $\lambda > 4.00253$ of Barequet, Rote, and Shalah~\cite{BarequetRoteShalah2016} (so $\lambda^2 > 16.0202464$), we obtain
\[
\lim_{n\to\infty} \left(\frac{a(n)}{A(2n)}\right)^{1/n}
\;=\; \frac{\mu}{\lambda^2}
\;<\; \frac{15.408541}{16.0202464}
\;<\; 0.96182.
\]
Consequently, in terms of the area $N = 2n$,
\[
\frac{a(N/2)}{A(N)} \;<\; (0.98073)^{N}
\]
for all sufficiently large even integers $N$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:existence} and Klarner's theorem~\cite{Klarner1967} give $a(n)^{1/n}\to\mu$ and $A(2n)^{1/n}\to\lambda^2$. Taking the quotient gives the stated limit. The bounds $\mu\le15.408541$ and $\lambda>4.00253$ give $\mu/\lambda^2<0.96182$ and $\sqrt{\mu}/\lambda<0.98073$. The second inequality gives the assertion for even area.
\end{proof}

\subsection{Comparison with Madras's pattern theorem}
\label{sec:madras}

The qualitative strict inequality $\mu<\lambda^2$ also follows from Madras's pattern theorem for lattice clusters~\cite{Madras1999}. In Figure~\ref{fig:prong} the cells $u$ and $v$ have only one neighbor each, namely $c$. They therefore cannot both be matched. The leaves share a second potential neighbor diagonally opposite $c$, so five prescribed vacancies suffice. The pattern occurs in arbitrarily large site animals, for example by extending a horizontal path to the left from $w$.

Madras's theorem gives exponential rarity of pattern avoidance for site animals counted up to translation. The corresponding rarity bound holds for free tileable shapes because every placement avoids the pattern and passage to free counts changes either count by a factor of at most eight. This application alone supplies no numerical rate. Corollary~\ref{cor:rarity} gives one by bounding $\sqrt{\mu}$ below $4$ independently of the pattern theorem.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.68]
  \foreach \x/\y in {0/1, 1/2, 2/1, 3/0, 2/-1} {
    \fill[red!8] (\x,\y) rectangle ++(1,1);
    \draw[red!50!black, dashed] (\x,\y) rectangle ++(1,1);
    \node[red!60!black, font=\scriptsize] at (\x+0.5,\y+0.5) {$\times$};
  }
  \fill[gray!22] (0,0) rectangle ++(1,1);
  \draw[thick] (0,0) rectangle ++(1,1);
  \node at (0.5,0.5) {$w$};
  \foreach \x/\y/\lbl in {1/0/$c$, 2/0/$u$, 1/1/$v$} {
    \fill[blue!16] (\x,\y) rectangle ++(1,1);
    \draw[thick] (\x,\y) rectangle ++(1,1);
    \node at (\x+0.5,\y+0.5) {\lbl};
  }
  \draw[thick, dotted] (-0.9,0.5) -- (0,0.5);
  \node[left, font=\small] at (-0.9,0.5) {rest of $P$};
\end{tikzpicture}
\caption{The crosses mark five required vacancies. Both $u$ and $v$ would need to pair with $c$. The cell $w$ allows attachment to a larger polyomino.}
\label{fig:prong}
\end{figure}

\subsection{Overview of the method}

Counting connected arrangements of $n$ dominoes (\OEIS{A056786}) can count a shape many times. For example, a $2\times k$ rectangle admits $F_{k+1}$ tilings in fixed coordinates, where $F_1=F_2=1$ are the initial Fibonacci numbers. In Section~\ref{sec:admissible} we distinguish one tiling of each region by a weight function. Testing just two families of alternating cycles gives local conditions that this distinguished tiling must satisfy.

Following the convolution approach of Bui~\cite{Bui2025}, we test one frontier cell at a time. Splitting a large frontier bounds its series by a product but admits pairs of configurations that cannot coexist. We condition some splits on a boundary cell and postpone others when a forbidden pinwheel can be completed in one or two moves. The key observation is that the ban imposed by each domino determines that domino uniquely. Thus the same masks used to exclude parallel pairs carry enough information to detect partial pinwheels. Section~\ref{sec:cert} shows how to remove the remaining excess through degree six while preserving a coefficientwise induction.

\section{Existence of the growth constant and admissible tilings}
\label{sec:admissible}

We first verify that the growth constant $\mu$ is well defined.

\begin{proposition}\label{prop:existence}
The limit $\mu = \lim_{n\to\infty} a(n)^{1/n}$ exists.
\end{proposition}

\begin{proof}
Given two translate classes of tileable polyominoes $P,Q$ of areas $2m,2n$, put the leftmost column of $Q$ immediately to the right of the rightmost column of $P$. Align the lowest cells of those columns horizontally. The two aligned cells share an edge, and the two tilings together tile $P\cup Q$.

Every column between the extremes of the union is nonempty. The cumulative area therefore increases strictly from left to right, so the vertical cut leaving area $2m$ on the left recovers $P$ and $Q$ up to translation. This proves $t(m+n)\ge t(m)t(n)$. Fekete's lemma gives the limit of $t(n)^{1/n}$, which is finite since $t(n)\le8A(2n)$. As $a(n)\le t(n)\le8a(n)$, the free counts have the same growth constant.
\end{proof}

We identify cells with their centers in $\ZZ^2$. A domino is an edge between adjacent centers. A center $(x,y)$ is even or odd according to the parity of $x+y$. We give the same parity to a square of cells as to its lower-left cell. Assign weights
\[
  w\bigl(\{(x,y),(x+1,y)\}\bigr)=(-1)^{x+y}y,\qquad
  w\bigl(\{(x,y),(x,y+1)\}\bigr)=0
\]
and write $W(T)=\sum_{d\in T}w(d)$.

\begin{definition}[Admissible tilings]\label{def:admissible}
A tiling is \emph{admissible} if it avoids the following configurations.
\begin{enumerate}[label=(\roman*)]
\item Two horizontal dominoes covering an even $2\times2$ square.
\item Two vertical dominoes covering an odd $2\times2$ square.
\item The four dominoes encountered from even to odd centers on a counterclockwise traversal of the eight perimeter cells of a $3\times3$ square. We call this the \emph{forbidden pinwheel}.
\end{enumerate}
A tiling satisfying (i) and (ii), with no condition on (iii), will be called \emph{pair-admissible}.
\end{definition}

\begin{lemma}[Alternating cycles and the maximizing tiling]\label{lem:admissible}
Let $C$ be a simple cycle of adjacent cell centers, traversed counterclockwise. Write $M_+$ for its edges traversed from even to odd centers and $M_-$ for the complementary matching. Then
\begin{equation}\label{eq:area}
 W(M_+)-W(M_-)=-\operatorname{area}(C).
\end{equation}
Every finite domino-tileable set in fixed coordinates, including a set with holes, has a unique maximum-weight tiling. This tiling is admissible. Each domino $d$ has a unique parallel neighbor $d^*$ with which it forms a forbidden $2\times2$ pair.
\end{lemma}

\begin{proof}
Orient each domino from its even endpoint to its odd endpoint. Its weight is the integral of $y\,dx$ in this direction. Traversing $C$ follows this orientation on $M_+$ and reverses it on $M_-$. Hence
\[
 W(M_+)-W(M_-)=\oint_C y\,dx=-\operatorname{area}(C).
\]
The last equality follows by summing the integrals around the enclosed unit faces of the lattice of centers. Each face contributes $-1$ and the integrals on shared edges cancel. The calculation uses the geometric interior of $C$ regardless of which cells belong to the region.

A maximum exists by finiteness. If two maximizing tilings differed, their symmetric difference would be a nonempty disjoint union of simple alternating cycles. On any one of these cycles one tiling contains $M_+$. Replacing just that matching by $M_-$ preserves the covered cells and strictly increases the weight by~\eqref{eq:area}, a contradiction.

On a $2\times2$ square with lower-left center $(x,y)$ the horizontal pair has weight $-(-1)^{x+y}$ and the vertical pair has weight zero. This proves the first two restrictions. The two $2\times2$ squares containing a given domino have opposite parity, which determines $d^*$ uniquely.

The perimeter cycle of a $3\times3$ square encloses area four in the lattice of centers. Its two matchings have weights $-2$ and $2$ (Figure~\ref{fig:pinwheel}). The third restriction follows from the same flip. Moreover, the four neighbors of the central cell are already covered, so the center must be absent in any region tiled by a configuration containing either matching.
\end{proof}

\begin{remark}
A tiling maximizes the weight if and only if it admits no weight-increasing alternating cycle flip. Indeed, comparison with any other tiling reduces to the cycles in their symmetric difference. Our counting argument uses only the local tests of Definition~\ref{def:admissible} and allows every tiling that passes them.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.68]
  \begin{scope}[shift={(0,0)}]
    \fill[blue!10] (0,0) rectangle (2,2);
    \draw[step=1, gray!60] (0,0) grid (2,2);
    \draw[very thick, red!75!black] (0.12,0.12) rectangle (1.88,0.88);
    \draw[very thick, red!75!black] (0.12,1.12) rectangle (1.88,1.88);
    \draw[very thick, red!75!black] (0.2,0.2) -- (1.8,1.8);
    \draw[very thick, red!75!black] (1.8,0.2) -- (0.2,1.8);
    \node[below, font=\small] at (1,-0.15) {$x+y$ even, $W_H = -1 < W_V = 0$};
    \node[below, font=\footnotesize] at (1,-0.65) {(horizontal pair forbidden)};
  \end{scope}
  \begin{scope}[shift={(9.2,0)}]
    \fill[orange!12] (0,0) rectangle (2,2);
    \draw[step=1, gray!60] (0,0) grid (2,2);
    \draw[very thick, red!75!black] (0.12,0.12) rectangle (0.88,1.88);
    \draw[very thick, red!75!black] (1.12,0.12) rectangle (1.88,1.88);
    \draw[very thick, red!75!black] (0.2,0.2) -- (1.8,1.8);
    \draw[very thick, red!75!black] (1.8,0.2) -- (0.2,1.8);
    \node[below, font=\small] at (1,-0.15) {$x+y$ odd, $W_V = 0 < W_H = +1$};
    \node[below, font=\footnotesize] at (1,-0.65) {(vertical pair forbidden)};
  \end{scope}
\end{tikzpicture}
\caption{The forbidden pairs of Lemma~\ref{lem:admissible} on a $2\times 2$ square with lower-left cell $(x,y)$.}
\label{fig:parity}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.84,>=Stealth]
  \foreach \offset/\start/\shade/\wt in {0/0/red/-2,6.4/1/teal/+2}{
    \begin{scope}[shift={(\offset,0)}]
      \fill[gray!18] (1,1) rectangle (2,2);
      \draw[gray!55] (0,0) grid (3,3);
      \node[font=\scriptsize] at (1.5,1.5) {hole};
      \foreach \x/\y [count=\i from 0] in
          {0/0,1/0,2/0,2/1,2/2,1/2,0/2,0/1}{
        \coordinate (p\i) at (\x+.5,\y+.5);
      }
      \foreach \i in {0,2,4,6}{
        \pgfmathtruncatemacro{\j}{mod(\i+1-2*\start+8,8)}
        \draw[line width=5mm,\shade!14,line cap=round] (p\i)--(p\j);
        \draw[->,very thick,\shade!70!black,shorten >=2pt,shorten <=2pt] (p\i)--(p\j);
        \fill (p\i) circle (1.7pt);
        \draw[fill=white] (p\j) circle (1.7pt);
      }
      \node[below] at (1.5,-.1) {$W=\wt$};
    \end{scope}
  }
  \draw[->,thick] (3.5,1.5)--node[above,font=\small] {$+4$} (5.9,1.5);
\end{tikzpicture}
\caption{The two pinwheels for an even lower-left cell. Arrows point from even (filled) to odd (open) centers. Flipping the forbidden matching on the left increases the weight by four. For an odd lower-left cell the two geometric patterns exchange roles.}
\label{fig:pinwheel}
\end{figure}

\section{Frontier states and combinatorial operations}
\label{sec:states}

Let $\mathcal{E}$ denote the set of all dominoes (edges between adjacent cells of $\ZZ^2$). For a domino $d = \{p, q\}$, write $N(d)$ for the exterior edge-neighborhood of $d$, i.e., the set of all cells not in $d$ that share an edge with $p$ or $q$. We write $F(z) \preceqcoeff G(z)$ for two formal power series with real coefficients to mean $[z^n] F(z) \le [z^n] G(z)$ for every $n \ge 0$.

By Lemma~\ref{lem:admissible}, the forbidden partner map is an involution, $(d^*)^*=d$. In our recurrence the only way to introduce a ban on $e$ is to place $e^*$. We can therefore read part of the placement history from the set $E$ of surviving bans. Write
\[
  G(E)=\{e^*:e\in E\}.
\]
In particular $G(E\cup\{d^*\})=G(E)\cup\{d\}$.

\begin{definition}[Frontier states and generating functions]\label{def:state}
A state $s=(A,B,E)$ consists of disjoint finite sets $A,B\subset\ZZ^2$ of active and blocked cells, respectively, and a finite set $E\subset\mathcal E$ of prohibited placements. Let $\mathcal F_s$ consist of the finite sets $T$ of pairwise disjoint dominoes with the following properties.
\begin{enumerate}[label=(\arabic*)]
\item $T$ is pair-admissible, covers no cell of $B$ and satisfies $T\cap E=\varnothing$.
\item Every edge-connected component of the cells covered by $T$ meets $A$.
\item $T\cup G(E)$ contains no forbidden pinwheel.
\end{enumerate}
Define
\[
  F_s(z)=F_{A,B,E}(z)=\sum_{T\in\mathcal F_s}z^{|T|}.
\]
\end{definition}

Only the dominoes of $T$ contribute to the degree and to the component test. Condition (3) is a test for containment of four specific edges, well defined even for arbitrary $E$. Each coefficient is finite, since every cell of a configuration of size $n\ge1$ is within distance $2n-1$ of $A$. If $G(E)$ already contains a forbidden pinwheel, then $F_s=0$. Otherwise the constant coefficient is one, and $F_s=1$ when $A$ is empty.

Let $s_0 = (\{p_0\}, \varnothing, \varnothing)$ be the \emph{root state} with a single active cell $p_0 \in \ZZ^2$. Since every nonempty configuration in $\mathcal{F}_{s_0}$ has all its connected components meeting the singleton $\{p_0\}$, it is connected and covers $p_0$. Each tileable translate class of area $2n$ has exactly $2n$ placements covering $p_0$. Translate any one of its cells to $p_0$. Two choices cannot give the same placement because a finite nonempty set has no nonzero translational period. Apply Lemma~\ref{lem:admissible} \emph{after} each translation, since translations can change parity. Distinct placements give distinct tilings by taking their underlying cell sets. Thus
\begin{equation}\label{eq:root-bound}
  \sum_{n\ge1}2n\,t(n) z^n \;\preceqcoeff\; F_{s_0}(z)-1 .
\end{equation}

We also have
\begin{equation}\label{eq:free}
  8\sum_{n\ge1}a(n)z^n\;\preceqcoeff\; F_{s_0}(z)-1+4z-28z^2 .
\end{equation}
Indeed, $2n\,t(n)\ge8a(n)$ for $n\ge4$. For $n=3$ each free shape has at least two translate classes. Otherwise it would be invariant under a quarter-turn followed by a translation, hence under rotation about some center by $90^\circ$. The cells then have orbits of size four apart from at most one fixed cell, impossible for six cells. For $n=2$ the tileable tetrominoes are the straight bar, square, L and skew shapes, with $2,1,8,4$ translate classes respectively. Thus $4t(2)-8a(2)=60-32=28$. At degree one, $a(1)=1$ and $t(1)=2$, giving $2t(1)-8a(1)=-4$. These two differences give the correction in~\eqref{eq:free}.

\subsection{Branching, splitting and relaxation}

\begin{proposition}\label{prop:ops}
Let $s = (A, B, E)$ be a state.
\begin{enumerate}[label=\textbf{(\arabic*)}]
\item \textbf{Single-site branching.} For any $p \in A$,
\begin{equation}\label{eq:branch}
F_{A,B,E}(z) \;=\; F_{A\setminus\{p\},\, B\cup\{p\},\, E}(z)
\;+\; z \sum_{\substack{d=\{p,q\} \in \mathcal{E} \\ q \notin B,\; d \notin E}}
F_{A'(d),\, B'(d),\, E'(d)}(z),
\end{equation}
where for each legal domino $d = \{p, q\}$ covering $p$,
\[
B'(d) = B \cup d, \qquad
A'(d) = (A \cup N(d)) \setminus B'(d), \qquad
E'(d) = E \cup \{d^*\},
\]
and $d^*$ is the unique forbidden parallel partner of $d$ from Lemma~\ref{lem:admissible}.

\item \textbf{Frontier splitting.} For any partition $A = U \mathbin{\dot\cup} V$,
\begin{equation}\label{eq:split}
F_{U \cup V,\, B,\, E}(z) \;\preceqcoeff\; F_{U,\, B,\, E}(z) \, F_{V,\, B \cup U,\, E}(z).
\end{equation}

\item \textbf{Constraint relaxation.} If $B_0 \subseteq B$ and $E_0 \subseteq E$, then
\begin{equation}\label{eq:relax}
F_{A,\, B,\, E}(z) \;\preceqcoeff\; F_{A,\, B_0,\, E_0}(z).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{(1)} If $p$ is uncovered, adding $p$ to $B$ and removing it from $A$ describes precisely the possible configurations, giving the first term of~\eqref{eq:branch}.

If $d=\{p,q\}$ covers $p$, delete it. The remaining dominoes avoid $B\cup d$ by disjointness and avoid $E\cup\{d^*\}$ by pair-admissibility and the original bans. Each component unaffected by deletion meets $A\setminus d$. Every component split off by deletion touches $d$ and hence meets $N(d)$. Conversely, on reinsertion every component meeting $N(d)$ joins the component of $p$, and the ban on $d^*$ prevents the only possible new forbidden pair. The pinwheel test is unchanged since
\[
 (T\setminus\{d\})\cup G(E'(d))=T\cup G(E).
\]
Thus deletion gives a bijection for fixed $d$. In particular, if $G(E)\cup\{d\}$ contains a forbidden pinwheel, the entire corresponding summand is zero.

\medskip
\noindent\textbf{(2)} Assign to $T_1$ all components meeting $U$, and set $T_2=T\setminus T_1$. Each $T_i\cup G(E)$ is a subset of $T\cup G(E)$, so neither part completes a pinwheel with the recorded history. Each component of $T_2$ avoids $U$ and meets $V$. Both parts inherit pair-admissibility and the exclusions from $B,E$. Union recovers $T$, and $|T|=|T_1|+|T_2|$, proving~\eqref{eq:split}.

\medskip
\noindent\textbf{(3)} Removing constraints on cells or placements can only enlarge the family. In particular $E_0\subseteq E$ implies $G(E_0)\subseteq G(E)$, so deleting a ban also weakens the pinwheel test.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.66]
  \begin{scope}[shift={(0,0)}]
    \draw[step=1, gray!40] (0,0) grid (4,4);
    \foreach \x/\y in {1/0, 2/0} {
      \fill[gray!45] (\x,\y) rectangle ++(1,1);
      \draw (\x,\y) rectangle ++(1,1);
    }
    \foreach \x/\y/\lbl in {1/1/$p$, 2/1/$a_1$, 0/2/$a_2$} {
      \fill[blue!15] (\x,\y) rectangle ++(1,1);
      \draw[thick, blue!60!black] (\x,\y) rectangle ++(1,1);
      \node[font=\small] at (\x+0.5,\y+0.5) {\lbl};
    }
    \node[below, font=\small] at (2,-0.25) {State $(A,B,E)$, pick $p\in A$};
  \end{scope}

  \draw[-{Stealth[length=2.4mm]}, thick] (4.35,2.55) -- (6.15,3.25);
  \node[above, font=\footnotesize] at (5.15,3.0) {empty};

  \draw[-{Stealth[length=2.4mm]}, thick] (4.35,1.45) -- (6.15,0.75);
  \node[below, font=\footnotesize] at (5.15,0.85) {$d=\{p,a_1\}$};

  \begin{scope}[shift={(6.5,2.1)}, scale=0.72]
    \draw[step=1, gray!40] (0,0) grid (4,4);
    \foreach \x/\y in {1/0, 2/0, 1/1} {
      \fill[gray!45] (\x,\y) rectangle ++(1,1);
      \draw (\x,\y) rectangle ++(1,1);
    }
    \foreach \x/\y/\lbl in {2/1/$a_1$, 0/2/$a_2$} {
      \fill[blue!15] (\x,\y) rectangle ++(1,1);
      \draw[thick, blue!60!black] (\x,\y) rectangle ++(1,1);
      \node[font=\scriptsize] at (\x+0.5,\y+0.5) {\lbl};
    }
    \node[right, font=\footnotesize] at (4.25,2.0) {$p \to B$};
  \end{scope}

  \begin{scope}[shift={(6.5,-1.5)}, scale=0.72]
    \draw[step=1, gray!40] (0,0) grid (4,4);
    \foreach \x/\y in {1/0, 2/0} {
      \fill[gray!45] (\x,\y) rectangle ++(1,1);
      \draw (\x,\y) rectangle ++(1,1);
    }
    \fill[green!22] (1,1) rectangle (3,2);
    \draw[very thick, green!50!black] (1.08,1.08) rectangle (2.92,1.92);
    \node[font=\scriptsize] at (2.0,1.5) {$d$};
    \foreach \x/\y in {0/1, 0/2, 1/2, 2/2, 3/1} {
      \fill[blue!15] (\x,\y) rectangle ++(1,1);
      \draw[thick, blue!60!black] (\x,\y) rectangle ++(1,1);
    }
    \draw[very thick, red!75!black, dashed] (1.14,2.14) rectangle (2.86,2.86);
    \node[red!75!black, font=\scriptsize] at (2.0,2.5) {$d^*$};
    \node[right, font=\footnotesize, align=left] at (4.25,2.0) {$d\to B'$,\\$N(d)\setminus B'\to A'$,\\$d^*\to E'$};
  \end{scope}
\end{tikzpicture}
\caption{Branching at $p$ in Proposition~\ref{prop:ops}(1). Gray cells are blocked and blue cells active. The dashed ban on $d^*$ records the placement of $d$.}
\label{fig:branch}
\end{figure}

\subsection{Symmetries of the states}

\begin{lemma}[Admissibility-preserving lattice isometries]\label{lem:isometry}
Let $\Phi(i, j) = t + i u + j w$ be a lattice isometry of $\ZZ^2$, where $t \in \ZZ^2$ and $u, w \in \{\pm e_1, \pm e_2\}$ are orthogonal unit vectors. Write $\parity(t) = (t_x + t_y) \bmod 2$, write $[u < 0] = 1$ if $u \in \{-e_1, -e_2\}$ and $0$ otherwise (similarly for $[w < 0]$), and write $[\text{swap}] = 1$ if $u = \pm e_2$ (axes interchanged) and $0$ if $u = \pm e_1$. Then $\Phi$ preserves admissibility of domino tilings if and only if
\begin{equation}\label{eq:parity-cond}
\parity(t) + [u < 0] + [w < 0] \;\equiv\; [\text{swap}] \pmod{2}.
\end{equation}
For any such $\Phi$, $F_{\Phi(A),\,\Phi(B),\,\Phi(E)}(z) = F_{A,B,E}(z)$. Moreover, for any finite nonempty $A$ inside an $8\times 8$ box centered around the bounding box of $A$, exactly $4$ of the $8$ orthogonal frames $(u, w)$ satisfy~\eqref{eq:parity-cond}.
\end{lemma}

\begin{proof}
The image under $\Phi$ of the local $2\times 2$ square with lower-left cell $(i, j)$ is the $2\times 2$ square whose four cells are $\Phi(i,j)$, $\Phi(i,j)+u$, $\Phi(i,j)+w$, and $\Phi(i,j)+u+w$. Moving from $\Phi(i,j)$ to the \emph{world} lower-left cell of this square adds $u$ if and only if $u < 0$, and adds $w$ if and only if $w < 0$. Each such unit shift flips the coordinate-sum parity by~$1$. Hence the world lower-left cell has parity
\[
\parity(t) + i + j + [u < 0] + [w < 0] \pmod{2}.
\]
The two pair restrictions are preserved when this parity agrees with the original parity for frames preserving the axes and differs for frames interchanging them. This is precisely~\eqref{eq:parity-cond}. If the condition fails, an allowed pair alone gives a counterexample.

Condition~\eqref{eq:parity-cond} also says that $\Phi$ interchanges the two cell colors exactly when it reverses planar orientation. Either both the orientation of a perimeter and the even-to-odd convention reverse, or both are preserved. Thus the forbidden pinwheel maps to a forbidden pinwheel. Uniqueness of the forbidden partner gives $\Phi(d^*)=\Phi(d)^*$ and hence $\Phi(G(E))=G(\Phi(E))$. Applying $\Phi$ to configurations gives the claimed equality of series.

Finally, swapping $(u, w) \mapsto (w, u)$ leaves the bounding-box offset $t$ and $[u<0]+[w<0]$ invariant while flipping $[\text{swap}]$, so in each of the four unordered pairs $\{(u,w), (w,u)\}$, exactly one frame satisfies~\eqref{eq:parity-cond}.
\end{proof}

\subsection{Conditioning a split on one boundary cell}

The components assigned to the two factors of~\eqref{eq:split} cannot touch along an edge. A single decision on one side of the cut can therefore exclude several cells on the other side.

\begin{proposition}[Conditioned splitting]\label{prop:condition}
Let $A=U\mathbin{\dot\cup}V$ and $u\in U$. For a legal domino $d$ covering $u$, let $s'_U(d)$ be the occupied successor in~\eqref{eq:branch} starting from $(U,B,E)$, and put $D_d=d\cup N(d)$. Then
\begin{equation}\label{eq:condition}
\begin{aligned}
 F_{A,B,E}(z)\preceqcoeff{}&
 F_{U\setminus\{u\},B\cup\{u\},E}(z)\,F_{V,B\cup U,E}(z)\\
 &+z\sum_{d\ni u\ \mathrm{legal}}
 F_{s'_U(d)}(z)\,F_{V\setminus D_d,B\cup U\cup D_d,E\cup\{d^*\}}(z).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Use the same assignment $T\mapsto(T_1,T_2)$ as in Proposition~\ref{prop:ops}(2). If $u$ is empty, the first product applies. Otherwise the domino $d$ covering $u$ belongs to $T_1$. Delete it there. No cell of $T_2$ can belong to $D_d$, since such a cell would overlap $d$ or belong to its component. Each component of $T_2$ therefore meets $V\setminus D_d$. Both cells of $d^*$ are blocked there, and $T_2\cup G(E)\cup\{d\}\subseteq T\cup G(E)$, so the second factor can retain the new ban as well. For fixed $d$ the two residual configurations determine $T$ by union and reinsertion of $d$. The alternatives are disjoint, proving~\eqref{eq:condition}.
\end{proof}

\section{Construction of the finite recurrence}\label{sec:policy}

\subsection{The first occupied domino}

Fix an ordering $p_1,\ldots,p_m$ of $A$. Follow the empty alternative in~\eqref{eq:branch} until the first occupied cell. With $B_r=B\cup\{p_1,\ldots,p_{r-1}\}$, let $s_r(d)$ be the occupied successor at $p_r$ using $B_r$ in place of $B$. Then
\[
 F_s(z)\preceqcoeff 1+z\sum_{r=1}^m
 \sum_{\substack{d=\{p_r,q\}\in\mathcal E\\q\notin B_r,\ d\notin E}}F_{s_r(d)}(z).
\]
The constant bounds the all-empty alternative. Each legal domino meeting $A$ occurs once, at its first tested endpoint. We may omit any term for which $G(E)\cup\{d\}$ contains a forbidden pinwheel. The exclusion holds for continuations of every size.

For example, take the forbidden matching in Figure~\ref{fig:pinwheel} with lower-left cell $(0,0)$. Its bottom domino $\{(0,0),(1,0)\}$ bans $\{(0,1),(1,1)\}$. As long as this ban is retained, the recurrence remembers the bottom domino. Placing the right and top dominoes then rules out the left domino $\{(0,1),(0,2)\}$. Projecting the two factors after a split can discard the original ban. Delaying the split preserves it.

\subsection{Projection to the base dictionary}

The base dictionary $\mathcal S_0$ contains $753{,}986$ states. Four $64$-bit masks $(A,H,V,B)$ on an $8\times8$ box encode the active cells, the horizontal and vertical bans, and the blocked cells. A bit in $H$ or $V$ records the left or bottom endpoint of a banned domino. We require $|A|\le12$ and Manhattan diameter at most seven. A priority search selects $600{,}000$ detailed states with blocked cells retained up to distance five from $A$. The program completes the dictionary with fallback states of diameter at most four and blocking radius three.

To \emph{project} a residual state, normalize it by Lemma~\ref{lem:isometry}, discard bans lacking two active endpoints and drop blocked cells outside the box. A stored state can represent the result if it has the same $(A,H,V)$ and a subset of the known blocked cells in that frame. These operations are instances of~\eqref{eq:relax}. In particular a lookup cannot introduce a ban to which we would incorrectly attribute a previous placement. In the stored dictionary the $343{,}614$ bans have pairwise compatible partners within each state, with both cells of every partner blocked. Each state retains at most three bans. Thus all base series have constant term one.

When one lookup fails, the program may split the frontier by~\eqref{eq:split} and project the factors separately. No active site is discarded. The search tries cuts perpendicular to $(1,1),(1,-1),(1,0),(0,1)$, considers both assignments of the two parts, and tests admissible frames tied on the first three masks. It rejects a proposal if the required factors cannot be represented.

For a fixed state, different orders and cuts give different valid rows. We choose among them by evaluating whole rows at a trial vector. For example, within a consecutive block of three or four sites, write $L$ for the sites still active in the block and $c(p,L)$ for the cost of the occupied alternatives at $p\in L$ after the other sites of the block have been emptied. With earlier blocks empty and later blocks active, the minimum over orders within this block is given by
\[
 J(\varnothing)=0,\qquad J(L)=\min_{p\in L}\{c(p,L)+J(L\setminus\{p\})\}.
\]
The minimum selects an order. The proof uses the polynomial for that order.

\subsection{Conditioned cuts and delayed splitting}\label{sec:merge}

We use two ways of retaining information at a projected product. First, we can condition a geometric cut on a site from a closest pair on opposite sides, trying both assignments in Proposition~\ref{prop:condition}. The branch leading to the cut already contributes $z$. An empty conditioned site therefore gives a product multiplied by $z$, and each occupied alternative gives a product multiplied by $z^2$.

Second, we can delay projection. Suppose a residual state $t$ has been bounded by a product $R_t(F)$ of base series. Return to $t$ \emph{before} splitting or relaxing any constraints and unroll the next occupied decision there. This gives another bound
\begin{equation}\label{eq:aux-row}
 F_t(z)\preceqcoeff 1+zP_t(F),
\end{equation}
where the factors on the right are obtained by projecting the new successors. We introduce a fresh auxiliary index for $t$ and replace $R_t(F)$ in the parent by this single variable. The substitution is valid because both constructions bound $F_t$. No comparison between the two bounds as formal series is required. Repeating the construction gives a finite tree, with a factor $z$ for each occupied decision along a path. Copying children before parents makes the auxiliary dependencies acyclic.

\subsection{Tracking incomplete pinwheels}\label{sec:tracking}

Let $d_1,\ldots,d_j$ be the dominoes placed since leaving a base state with bans $E$. Until projection, we retain all new bans, even when their endpoints cease to be active. Thus the history available on this branch is exactly
\begin{equation}\label{eq:history}
 G\bigl(E\cup\{d_1^*,\ldots,d_j^*\}\bigr)
   =G(E)\cup\{d_1,\ldots,d_j\}.
\end{equation}
Each domino belongs to two possible forbidden pinwheels. Orient the domino from even to odd. The center must lie to its left, one step from either endpoint. At a tracked decision, the program tests both possibilities and uses~\eqref{eq:branch} to omit an alternative that completes a forbidden pinwheel. For a partial pinwheel, the following two rules determine which further delays to try.
\begin{enumerate}[label=(\roman*)]
\item If three dominoes are known and the fourth is legal and meets the frontier, unroll one more occupied decision. Omit the product for the closing domino.
\item If two dominoes are known, the two missing placements are legal and at least one meets the frontier, unroll one more occupied decision. On each resulting branch where a pinwheel is one placement short, apply the first rule when possible. This can add two levels of auxiliary rows.
\end{enumerate}
The intervening empty decisions are included in each unrolling. We project the remaining alternatives in the usual way. In particular, these rules never assume that the next domino belongs to the pinwheel.

To identify a product for replacement, the program replays the site decisions and checks the ordered factors against the saved rows. It verifies that each affected auxiliary has a single parent, so the history used in~\eqref{eq:history} belongs to that branch. For the two-level extensions a second test keeps an explicit list of placements, starting with the partners of the base bans. It compares the weights of both perimeter matchings and checks agreement with the ban test at every closure. The active cells, blocks and bans saved after the first placement fit in $[-2,9]^2$ for a base box $[0,7]^2$.

The longest path before projection places five dominoes. A placement increases the frontier by at most five sites and extends its coordinate range by at most two. Hence the frontier has at most $12+5\cdot5=37$ sites in $[-10,17]^2$. The program uses $40$ slots at this depth. The $64\times64$ working grid contains the neighboring cells, candidate rings and all inspected $8\times8$ frames.

\subsection{The polynomial system}

The search uses ordinary delays of up to two additional placements, conditioned cuts and the targeted decisions above. In choosing a further delay after $j$ placements, it compares the proposed bound with the projected product after deducting from each its prefix through degree $6-j$. Indeed, multiplication by the path factor $z^j$ puts that prefix within the correction of Section~\ref{sec:cert}. This comparison and the ranking of base rows by estimated influence affect only which inequalities we keep.

Table~\ref{tab:rows} gives the composition of the final system. The last group consists of $1{,}061{,}007$ rows for the first additional decision and $1{,}066{,}354$ for the next. Each of the latter omits one closing product. We keep unused auxiliary definitions, which cannot change the other inequalities.
\begin{table}[htbp]
\centering
\caption{Rows in the certificate of Theorem~\ref{thm:main}.}
\label{tab:rows}
\begin{tabular}{@{}lr@{}}
\toprule
Source of rows & Number\\
\midrule
Base dictionary & $753{,}986$\\
Ordinary delayed splits & $1{,}963{,}617$\\
Targeted delays with one placement missing & $114{,}042$\\
Targeted delays with two placements missing & $2{,}127{,}361$\\
\midrule
Total & $4{,}959{,}006$\\
\bottomrule
\end{tabular}
\end{table}

Counting with multiplicity, the system has $74{,}080{,}477$ nonconstant products. Write the positive polynomial of row $i$ as
\begin{equation}\label{eq:positive}
 H_i(z,X)=1+zP_i(X)+z^2Q_i(X).
\end{equation}
Here $P_i$ and $Q_i$ have nonnegative integer coefficients. Only conditioned cuts contribute to $Q_i$, so $Q_i=0$ on auxiliary rows.

\section{Exact coefficient corrections and certification}\label{sec:cert}

Splitting admits pairs of configurations that overlap or touch. Projection can also forget a recorded domino and allow a pinwheel that uses it. We correct the combined excess by counting the true coefficients of each base state independently. This avoids counting a configuration twice when it exhibits several violations.

\subsection{The corrected system}

Let $X_i=F_i$ on the base dictionary. On auxiliary indices define $X_i$ by \emph{equality} to $H_i(z,X)$ in increasing order of index. This is a finite substitution because each auxiliary row uses only base indices and earlier auxiliary indices. By~\eqref{eq:aux-row} and positivity, these series majorize the corresponding combinatorial series. Thus
\[
 X_i\preceqcoeff H_i(z,X)
\]
for every index. Using the same auxiliary series to compute the corrections and to evaluate the certificate is essential.

Write $[Y]_h=\sum_{j=0}^h([z^j]Y)z^j$ for truncation, applied entrywise to vectors. For each base row $i$ we count $[F_i]_6$ exactly and set
\begin{equation}\label{eq:debit}
 D_i(z)=[H_i(z,X)]_6-[F_i]_6
       =\sum_{j=1}^6\delta_{ij}z^j .
\end{equation}
Put $D_i=0$ for auxiliary rows. All $\delta_{ij}$ are nonnegative, and the program checks that $\delta_{i1}=0$. Since every product in~\eqref{eq:positive} carries at least one $z$, the coefficients of $H_i$ through degree six use only the coefficients of its inputs through degree five. In particular, computing a sixth-degree correction at $i$ does not require the sixth-degree counts of its successors.

By construction, $H_i(z,X)-D_i(z)$ agrees with $F_i$ through degree six on every base row and retains the original upper coefficients thereafter. Hence
\begin{equation}\label{eq:corrected}
 X_i\preceqcoeff H_i(z,X)-D_i(z).
\end{equation}
Once computed, $D_i$ is a fixed polynomial independent of the numerical trial vector.

\begin{proposition}[Truncated induction with fixed corrections]\label{prop:induction}
Suppose that nonnegative series $X_i$ satisfy~\eqref{eq:corrected} with $H_i$ as in~\eqref{eq:positive} and $\deg D_i\le K$. Let $x>0$. If a finite vector $v$ satisfies
\begin{equation}\label{eq:cert-ineq}
 [X_i]_K(x)\le v_i,\qquad H_i(x,v)-D_i(x)\le v_i
 \qquad\text{for every }i,
\end{equation}
then $X_i(x)\le v_i$ for every $i$.
\end{proposition}

\begin{proof}
The first inequality gives the base case $h=K$. Assume $[X]_h(x)\le v$ for some $h\ge K$. To compute $H_i$ through degree $h+1$ it suffices to truncate each input through degree $h$. Moreover, the entire correction is already present. Consequently
\[
\begin{aligned}
 [X_i]_{h+1}(x)
 &\le [H_i(z,[X]_h)]_{h+1}(x)-D_i(x)\\
 &\le H_i(x,[X]_h(x))-D_i(x)\\
 &\le H_i(x,v)-D_i(x)\le v_i .
\end{aligned}
\]
The second line drops the truncation only on a series with nonnegative coefficients. The third uses monotonicity in the inputs. Taking the increasing limit of the partial sums proves the claim.
\end{proof}

We apply Proposition~\ref{prop:induction} with $K=6$. The first test of~\eqref{eq:cert-ineq} uses the exact truncations of the base series and the truncations of the auxiliary series obtained by finite substitution.

\subsection{Counting the first coefficients}\label{sec:counts}

First count pair-admissible continuations $T$ subject to the blocks, bans and component test, temporarily omitting condition (3) of Definition~\ref{def:state}. A continuation of size $k$ lies within distance $2k-1$ of its active set. Padding the $8\times8$ window by that margin on all four sides gives grids of side $26$ and $30$ for $k=5,6$. The equal shifts of both coordinates preserve parity.

Let $R$ be the set of available domino placements, initially all edges disjoint from $B$ and outside $E$. Let $W\subseteq R$ consist of edges meeting $A$. Every nonempty configuration contains an edge of $W$. Choose the least such edge $e$ present, in a fixed order. Remove from $R$ all earlier edges of $W$, all edges meeting $e$, and $e^*$. Call the result $R'$. Let $C(e)$ consist of edges having an endpoint adjacent to an endpoint of $e$. The new set of choices is
\[
 W'=(W\cup C(e))\cap R'.
\]
Indeed, deleting $e$ leaves components that either meet the old frontier or touch $e$. Conversely, reinsertion gives a pair-admissible configuration with the prescribed least edge. An edge newly exposed by $e$ may precede $e$ in the order. The exclusion of earlier edges applies only to the old $W$.

When two dominoes remain, the enumerator counts compatible unordered pairs in $W$ and then pairs with one edge $e\in W$ and one compatible edge in $C(e)\cap(R\setminus W)$. These cases are disjoint and exhaustive. Bit masks implement the counts. At most $12+5j$ sites can be active after $j$ placements, so even $148^6$ bounds the number of paths of any fixed length at most six. All counts fit in unsigned $64$-bit integers.

The depth-six enumeration covers every base state and checks the first five coefficients against the depth-five enumeration.

\subsection{Removing forbidden pinwheels}\label{sec:pinwheels}

\emph{Pinwheels entirely in $T$.} First remove continuations containing a forbidden pinwheel among their own dominoes. Through degree six, $T$ can contain at most one such pinwheel. To see this, consider two distinct $3\times3$ windows. With centers one lattice step apart horizontally, their perimeters intersect in two horizontal pairs, one at the top and one at the bottom. A pinwheel uses opposite halves of its top and bottom sides, so it cannot use both shared edges. The vertical case follows by interchanging axes. With centers one step apart in both coordinates, at most two perimeter cells are shared. If either coordinate differs by at least two, at most three cells are shared. Thus two pinwheels share at most one domino and their union requires at least seven. Only one matching per window is forbidden.

For each possible forbidden pinwheel $L$, count the pair-admissible completions containing $L$. Reject any $L$ violating $B$ or $E$, and exclude all placements conflicting with its four dominoes. With $k-4$ dominoes left, the perimeter must lie at minimum distance at most $2(k-4)$ from $A$, since the component containing it must reach $A$.
\begin{enumerate}[label=(\roman*)]
\item If $L$ meets $A$, its component already meets the frontier. For the remaining zero, one or two dominoes, use the preceding counting rule with the available edges meeting $A$ or touching $L$.
\item Otherwise take the least additional edge $e$ meeting $A$, excluding earlier such edges. If $e$ touches $L$, a further domino may meet $A$ or touch $e$ or $L$. If $e$ does not touch $L$, a second edge is necessary. It must touch $L$ and either meet $A$ or touch $e$.
\end{enumerate}
The two extra edges may belong to distinct components meeting $A$.

\emph{Pinwheels using the history.} We must also remove continuations that complete a pinwheel with $G(E)$. Each recorded partner lies in the base box, so every such ring lies in the padded grid. For each recorded domino the program inspects both forbidden pinwheels containing it. For each distinct candidate $L$, set $C_L=L\setminus G(E)$ and discard the candidate if a domino of $C_L$ meets $B$ or belongs to $E$. The program checks two properties on the entire dictionary. Each surviving $C_L$ has three dominoes, and each of its components meets $A$. There are $350{,}013$ such triples across $292{,}260$ base states.

Fix one triple $C_L$ in advance. It already passes the component test. Remove the placements conflicting with it and apply the least-edge recursion to at most three additional dominoes, starting from the available edges meeting $A$ or touching $C_L$. This enumerates the pair-admissible continuations containing $C_L$ exactly once for this choice of $L$.

Different choices can now overlap because the degree counts only new dominoes. Order the candidate rings by their centers in a fixed grid order. Reject a completion if it contains a forbidden pinwheel entirely in $T$ or if it completes any earlier candidate with the history. The program checks the initial triple and tests each new edge as it is added. Both rejection conditions persist under further additions. Each continuation to be removed at this stage is therefore counted once, at its first completed candidate in the fixed order. This yields the exact coefficients for~\eqref{eq:debit}.

At the root, $G(E)$ is empty. The degree-four count drops from $12{,}304$ to $12{,}296$ because each of the eight perimeter cells of a forbidden pinwheel can be placed at the root. At degree six the count drops from $2{,}467{,}044$ to $2{,}460{,}540$. A separate site recursion starts with the recorded dominoes and tests the two matching weights directly. It confirms the coefficients through degree five on $148$ states and through degree six on $19$ of them, including the root.

\subsection{Integer arithmetic}

Set $M=10^6$, $B=15{,}408{,}541$, $b=B/M$, $x=M/B$ and $S=2^{32}$. In this subsection $B$ denotes the integer numerator of the bound. Write $v_i=u_i/S$ with integers $u_i\ge S$. For each product with indices $j_1,\dots,j_d$ start at $p_0=S$ and compute
\[
 p_r=\left\lceil p_{r-1}u_{j_r}/S\right\rceil,\qquad 1\le r\le d .
\]
Then $p_d\ge S\prod_r v_{j_r}$. Let $L_i$ and $J_i$ be the sums of these rounded products for $P_i$ and $Q_i$, respectively. To get a \emph{lower} bound $c_i$ for $S D_i(x)/x$, start at $c=0$ and, for $j=K,K-1,\dots,2$, replace
\[
 c\ \longleftarrow\ \left\lfloor \frac{M(S\delta_{ij}+c)}{B}\right\rfloor ,
\]
using zero for absent coefficients. Here $\delta_{i1}=0$. With $c_i$ the final value, the integer
\[
 R_i(u,B)=L_i+\left\lceil MJ_i/B\right\rceil-c_i
\]
is an upper bound for $S(P_i(v)+xQ_i(v)-D_i(x)/x)$. The second test of~\eqref{eq:cert-ineq} follows from
\begin{equation}\label{eq:int}
 M R_i(u,B)\le B(u_i-S).
\end{equation}
In particular the verifier requires zero cost when $u_i=S$. The first test evaluates the prefix through degree six by Horner's rule with \emph{upward} rounding, including the linear coefficient.

The verifier uses unsigned $128$-bit intermediates and checks narrowing conversions. A product of two unsigned $64$-bit integers plus $S-1$ fits in $128$ bits. The Horner numerators are below $2^{117}$ since $M<2^{20}$, $S=2^{32}$ and the coefficients and running values fit in $64$ bits. An independent Python audit reconstructs the discrepancies, evaluates the products with arbitrary-precision integers and clears the powers of $S$ and $B$ in both tests. It uses no rounding. This verifies the arithmetic given the rows and counts. Their combinatorial construction is also needed for the proof.

\subsection{The trial vector}

The row search supplies an initial vector, which is stored with the polynomial system. The final computation uses $80$ simultaneous updates with target $T=31{,}850{,}000{,}000$ and initial trial numerator $15{,}600{,}000$. At each step compute $r=R_{s_0}(u,B_{\rm old})$, set $B_{\rm new}=\lceil Mr/(T-S)\rceil$, and update
\[
 u'_i=S+\left\lceil (T-S)R_i(u,B_{\rm new})/r\right\rceil .
\]
The root charge is positive. Since $T<2^{35}$, the update numerators including rounding are below $2^{100}$. We check both inequalities in~\eqref{eq:cert-ineq} on the resulting vector at the claimed rational point. No convergence assumption on these updates enters the proof.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The construction of Section~\ref{sec:policy} gives the positive system~\eqref{eq:positive}. The enumerations of Sections~\ref{sec:counts} and~\ref{sec:pinwheels} give the fixed corrections in~\eqref{eq:corrected}. At $B=15{,}408{,}541$ the integer checks establish both inequalities in~\eqref{eq:cert-ineq} on all $4{,}959{,}006$ rows. Thus Proposition~\ref{prop:induction} yields
\[
 F_{s_0}(1/b)\le v_{s_0}=\frac{31850000000}{4294967296}.
\]
Applying~\eqref{eq:root-bound} proves the weighted bound. By~\eqref{eq:free},
\[
 \sum_{n\ge1}a(n)b^{-n}\le
 \frac18\left(\frac{31850000000}{4294967296}-1+\frac4b-\frac{28}{b^2}\right)<0.8197 .
\]
Consequently $a(n)b^{-n}\to0$ and the limit in Proposition~\ref{prop:existence} is at most $b$.
\end{proof}

\begin{remark}[A small enumeration and a tighter sum]\label{rem:small}
The program \texttt{pinwheel/series.py} enumerates rooted admissible tilings through five dominoes. Starting with each possible root domino, it successively adds a disjoint adjacent domino, rejects forbidden pairs and pinwheels, and identifies equal sets of placements. Every such tiling can be grown in the order of a rooted spanning tree of its domino adjacency graph. Every prefix inherits admissibility. Taking cell unions and identifying lattice isometries gives the free counts by Lemma~\ref{lem:admissible}.

Writing $r_n=[z^n]F_{s_0}$, we obtain
\[
\begin{aligned}
 (r_1,\ldots,r_5)&=(4,60,864,12296,174160),\\
 (a(1),\ldots,a(5))&=(1,4,23,211,2227).
\end{aligned}
\]
Since $2n\,t(n)\ge12a(n)$ for $n\ge6$, subtracting the first five terms before bounding the tail yields
\[
 \sum_{n\ge1}a(n)b^{-n}
 \le \sum_{n=1}^5 a(n)b^{-n}
 +\frac{v_{s_0}-1-\sum_{n=1}^5 r_n b^{-n}}{12}
 <0.5318 .
\]
\end{remark}

\clearpage
\section{Reproducing the certificate}\label{sec:reproduce}

The source supplement contains the row generator, the exact counters and two arithmetic checks. On a $64$-bit x86 Linux system with Bash, GCC supporting C++20, OpenMP and unsigned $128$-bit integers, GNU core utilities and Python~3.9 or later, run
\begin{verbatim}
bash verify.sh
\end{verbatim}
The script creates a fresh working directory and retains the intermediate files. The reference computation used GCC~14.2 and Python~3.13. The binary files use native byte order. The verification record gives the hashes and the correspondence between the source files and the construction.

The source computation uses three groups of programs. The files in \texttt{coupled/} construct the dictionary and the initial polynomial rows using \texttt{A056785-iterate.cpp}. The counters in \texttt{coupled/}, \texttt{full6/}, \texttt{pinwheel/} and \texttt{persistent/} compute the coefficients of Definition~\ref{def:state}. The programs in \texttt{persistent/} and \texttt{deeper/} replay the chosen branches and insert the auxiliary rows of Section~\ref{sec:tracking}. The solver recomputes the corrections for the resulting system.

For a separate arithmetic check, extract \texttt{A056785-certificate.zip} into an empty directory and run
\begin{verbatim}
sha256sum -c archive.sha256
python3 audit.py all.bin history.bin all.cert
\end{verbatim}
The three inputs are the positive polynomial system, the exact base coefficients through degree six and the integer vector. The checker recomputes the corrections and verifies both tests of~\eqref{eq:cert-ineq} on every row. This checks the arithmetic conditional on the supplied rows and counts. To regenerate the trial vector as well, place the archive alongside \texttt{verify.sh} and run \texttt{bash verify.sh --checkpoint}.

\end{document}